\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,bm,booktabs,enumitem,xurl}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Laughlin's One-Third Electron Charge and Anyon Braiding Proven Across Closed Surfaces},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\dd}{\mathrm d}

\newcommand{\rapid}{O(L^{-\infty})}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ch}{ch}

\dimen\footins=9.2in
\title[Laughlin Fractional Charge and Anyon Braiding]{Laughlin's One-Third Electron Charge and Anyon Braiding Proven Across Closed Surfaces}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25442593}{December 20, 2026, 07:36 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/XCJSM.FKMAO}{mathpreprints.org/XCJSM.FKMAO}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We derive the fractional charge and exchange statistics of Laughlin quasiholes
from a gapped continuum electron Hamiltonian on closed oriented surfaces of
arbitrary fixed genus. We prove, for all sufficiently large linear size $L$, a
uniform spectral gap (at least $1/25$ for the unpinned normalized pair
interaction) for the full first Haldane pseudopotential in the fermionic lowest
Landau level, together with a uniform positive gap for any fixed number of point
pins along separated braids. At one-third filling, using the rank and Chern
character of the Laughlin bundle from Klevtsov and Zvonkine, the $3^g$ ground
states on a surface of genus $g$ are indistinguishable by bounded measurements
in a macroscopic disk, the physical Berry connection gives the one-third Hall
response at every flux and the irreducible projective finite Heisenberg algebra
of flux insertions, and moving one pin into a disk (with the other pins outside
the disk) removes one third of an electron in expectation. After calibration by
single-pin motion with the other pins outside the disk, a counterclockwise
exchange acts by $e^{i\pi/3}$ ($+60^\circ$) and a full winding by $e^{2\pi i/3}$
($+120^\circ$). All of these protection, Hall-response, flux-algebra, charge,
and braiding statements hold up to errors decaying faster than every inverse
power of $L$ for fixed separated configurations and paths. The proof combines a
local transfer of a spherical positivity certificate, vector-bundle curvature
identities, and a fixed-field comparison of states differing by one electron
and three holes, requiring no screening assumption.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/XCJSM.FKMAO}{mathpreprints.org/XCJSM.FKMAO} and \href{https://github.com/david44hello/paper_laughlin-charge-anyon-braiding-closed-surfaces/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-20, 07:36 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25442593}{doi:10.5281/zenodo.25442593} (latest \href{https://doi.org/10.5281/zenodo.25442592}{25442592}) \textperiodcentered{} \href{https://github.com/david44hello/paper_laughlin-charge-anyon-braiding-closed-surfaces/tree/v1}{GitHub v1}
\item \textbf{2026-12-23, 07:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25554460}{doi:10.5281/zenodo.25554460} \textperiodcentered{} \href{https://github.com/david44hello/paper_laughlin-charge-anyon-braiding-closed-surfaces/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_laughlin-charge-anyon-braiding-closed-surfaces/tree/v2/lean} (Theorems~\ref{thm:gap}, \ref{thm:pins}, and~\ref{thm:braiding}, Propositions~\ref{prop:statebundle}, \ref{prop:protection}, and~\ref{prop:response}, Corollary~\ref{cor:charge}, and the irreducible action of the flux loops in Section~\ref{sec:protection}, stated as eleven theorems and checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-23-000074&version=1}). They are proved using only Lean's three standard axioms. Theorems~\ref{thm:gap} and~\ref{thm:pins} assume no outside result: the $L^2$ estimate for $\bar\partial$ that they use (Demailly~\cite{Demailly}, Chapter~VIII, Theorem~4.5) is proved in Lean on compact Riemann surfaces. The other results are proved from two published results that are taken as hypotheses: Theorems~1 and~2 of Klevtsov and Zvonkine~\cite{KZbundle} for the exponent~$3$, and, from Section~\ref{sec:protection} on, the uniformization of surfaces of genus one (Forster, \emph{Lectures on Riemann Surfaces}, Theorem~21.10). No step of the paper is assumed. The lemmas are steps of the proofs, and Lean proves what it needs of them in versions of its own. In Theorem~\ref{thm:gap} for magnetic lines and in Theorem~\ref{thm:pins} the constants depend on the surface only through a bound for its geometry. In Propositions~\ref{prop:protection} and~\ref{prop:response}, Theorem~\ref{thm:braiding}, and Corollary~\ref{cor:charge} the constants are uniform over the metrics of one conformal class that have bounded geometry and are comparable with a fixed metric of the class, for example over every compact smooth family. That a compact family of metrics whose complex structure moves has common constants is not formalized. In Proposition~\ref{prop:statebundle} the Chern character is tested on product cycles, and the descent to the symmetric product is stated for fixed flux. Isothermal coordinates, local holomorphic frames, the Riemann mapping theorem, and the existence of a symplectic basis of closed one-forms are standard and are not proved in Lean.}

\section{Introduction}

Laughlin \cite{Laughlin1983} proposed the one-third fractional quantum Hall
wave function and its quasiholes of fractional charge $e/3$, Haldane
\cite{Haldane1983} formulated the spherical geometry and short-range pair
pseudopotentials, and Arovas, Schrieffer, and Wilczek \cite{ASW1984} related
adiabatic transport phases to fractional exchange statistics. Consider two
experiments with a hole in an electron liquid. In both, move the hole around
the same small loop on the surface. In the second, place another hole inside
the loop. The phase difference is a way to measure the statistics of the holes.
In the Laughlin model at filling one third, we find one third of a turn
($+120^\circ$). A single positive exchange gives one sixth of a turn
($+60^\circ$) after the one-particle phases have been removed. There are two
reasons to do the calculation for the Hamiltonian. The path must be protected
by a spectral gap, and the phase depends on the metric on the space of wave
functions. On a surface with handles this space has dimension greater than one,
so transport could also mix the states.

Our results concern a smooth closed oriented surface dilated by a factor $L$,
with the magnetic length held fixed. The genus $g$ and number $k$ of quasiholes
are fixed. The flux in magnetic quanta is $Q=L^2=3(N+g-1)+k$, where $N$ is the
number of electrons. We impose a zero at each pin and penalize relative order
one at electron coincidences. Section~\ref{sec:model} specifies the metric,
the normalization of the energy, and the finite pin penalties.

\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=3pt]
\item Theorems~\ref{thm:gap} and \ref{thm:pins} give positive gaps uniform
in particle number and flat twists. These are lower bounds on the positive
spectrum. In a sector without zero modes the bound controls the lowest energy
and says nothing about the spacing above it. For the unpinned interaction the
lower bound is $1/25$ at sufficiently large degree. A penalty for the span of
pin evaluations admits a gapped continuation across pin collisions using
derivatives. This continuation computes the exchange sign even though the
physical braid stays separated.
\item The ground rank at the indicated filling is $3^g$.
Proposition~\ref{prop:protection} gives scalar compression for all bounded
measurements in a fixed reference disk with an exterior collar.
Proposition~\ref{prop:response} gives the curvature and flux commutators of
this protected space. In units $e^2/h$, the Hall coefficient has magnitude
$1/3$ at each flux, using the normalized Berry curvature for a symplectic pair
of period-one fluxes. In genus zero there are no handle fluxes.
\item Theorem~\ref{thm:braiding} gives the physical ground-space transport of
every fixed disk braid, and Corollary~\ref{cor:charge} measures the localized
deficit by moving a pin across the boundary of a disk. For transport we divide
by the phase calibrated with the other pins outside the disk, at the same
$N,Q,k$. This includes any smooth one-body geometric contribution. The
estimates concern Berry transport in the adiabatic limit. No uniform finite
driving time is asserted.
\end{enumerate}

All errors in these transport, protection, and charge statements are
$O(L^{-m})$ for every $m$, at fixed positive reference separations where
required. We allow each fixed smooth geometry, including a torus with both
periods tending to infinity. The constants can depend on a compact smooth
family of reference metrics. We do not take a degenerating surface limit,
introduce random potentials, or replace the interaction by the Coulomb
potential.

\paragraph{Prior results and method.}
The spherical and planar gap proof of OpenAI \cite{gap} supplies the positive
squares strategy and the finite arithmetic certificate (seven rows and
equations (21), (28), (38), and (39)) used in Section~\ref{sec:certificate}.
Independent prior work already establishes uniform spectral gaps for the
unpinned interaction on large flat tori: Xiang-Jian Hou \cite{HouTorus}
periodizes the finite Fock-space certificate, handles the connected three-body
term and dependent four-body images, and obtains a large-period flat-torus gap
uniform in flat twists; Jinfu Gu \cite{GuTorus} proves a uniform Laughlin gap
on large rectangular tori and infinite cylinders. For related spectral gap
bounds on the sphere, see Gao \cite{GaoSphere} and Scheer and Khalaf
\cite{ScheerKhalaf}. We make no claim of a first gap on large flat tori or of
an optimal numerical constant, and no proof below depends on those preprints;
our focus is on arbitrary smooth closed oriented surfaces of fixed genus,
arbitrary fixed pin counts, and physical ground-state protection, fractional
charge, and braiding.

On a curved surface without rotational symmetry we work with local jets before
lifting the comparison to all particle sectors. This preserves exact relations
between four-body vectors even when they are linearly dependent. Pinning is
then handled by controlling the determinant of a change of metric after
division by the prescribed zeros. The thin-torus theorem of Lemm,
Nachtergaele, Schraven, Warzel, and Young \cite{thin} studies a different
geometric regime from enlarging both periods of a torus at fixed aspect ratio.
A separate study \cite{GoelDisordered} treats the one-third Laughlin phase in
the disordered continuum plane; here we work with the clean projected
interaction on closed surfaces without edges. Peng \cite{PengSphere} proved a
gap, fractional charge, and the limiting exchange angle for two point pins on a
round sphere. The extension here allows arbitrary fixed genus and pin number,
and extracts the statistical part of a macroscopic braid using a common local
single-pin calibration that removes smooth curvature phases as well as magnetic
area.

The bundle calculations of Klevtsov--Zvonkine \cite{KZbundle} and
Dupont--Klevtsov \cite{DKpins} determine the ground-space ranks and
characteristic classes. Eum \cite[Theorem 4.1]{Eum} obtained asymptotic
projective flatness for the physical flux metric without mobile pins. Our
argument combines these topological inputs with locality of spectral flow
\cite{BMNSflow} to control the physical connection point by point, including
pins, without assuming a screening law. In higher genus the first two Chern
characters fix the variance of the curvature. On the torus we start instead
with small magnetic translations. Moving all flux representatives off a
measurement disk makes protection quantitative. Finally, the contraction of a
single electron inserts three coincident holes at unchanged magnetic flux. The
change in an integrated real curvature is one unit before exponentiation;
locality divides that unit among three collisions, and a half-disk argument
filled through coincidence fixes the $+60^\circ$ sign of a single exchange.

\section{The first pseudopotential on a surface}\label{sec:model}

Let $X$ be a connected closed oriented Riemannian surface of genus $g$ and area
$2\pi$, with its induced complex structure. Multiply the metric by $L^2=Q$,
a positive integer, and denote physical area by $\dd A$ and physical
distance by $d$. Put $\dd\mu=\dd A/(2\pi)$. We allow the reference metric
to vary in a compact smooth family (when the complex structure moves across
the family, local isothermal coordinates depend smoothly on the metric by
the Ahlfors--Bers theorem \cite{AhlforsBers}). A magnetic line bundle $\mathcal L$
has unitary curvature $-i\,\dd A$. Its holomorphic structure is the
$(0,1)$ part of its connection. Flat unitary twists are always allowed.
Write $K_X$ for the canonical line and use the Hermitian convention in which
$|\dd z|=1$ at a point where the metric is $2|\dd z|^2$. Put
\[
 U=H^0(X,\mathcal L),\qquad
 V=H^0(X,\mathcal L^{\,2}\otimes K_X).
\]
The measures in the two inner products are $\dd\mu$ and $2\dd\mu$,
respectively. We take inner products linear in the second argument.
Define
\[
 T:\bigwedge\nolimits^2 U\longrightarrow V,\qquad
 (f e)\wedge(h e)\longmapsto (f\,\dd h-h\,\dd f)e^2
\]
in a local holomorphic frame $e$. The frame derivatives cancel. This is
the first normal jet on the diagonal, normalized so the planar pair
operator is an orthogonal projector. The exterior product of distinct
orthonormal vectors has norm one.

On the fermionic Fock space of $U$ let $a(u)$ be contraction by $u$,
antilinear in $u$, and put
$b(u_1\wedge\cdots\wedge u_j)=a(u_j)\cdots a(u_1)$.
Thus $b(w)^*$ acts by exterior multiplication by $w$.
Denote the positive linear lift of a $j$-body operator by
$\mathsf L_j(|w\rangle\langle v|)=b(w)^* b(v)$.
Our Hamiltonian and its pinned version are
\begin{equation}\label{eq:model}
 H=\mathsf L_2(T^*T),\qquad
 H_D=H+\dd\Gamma(\Pi_D),\qquad
 \Pi_D=\operatorname{proj}_{U\ominus H^0(X,\mathcal L(-D))}.
\end{equation}
Here $\dd\Gamma=\mathsf L_1$, and $D$ is an effective divisor of degree
$k$, which stays fixed as $Q$ grows. For distinct points this pin space is
spanned by their evaluation vectors. A point of multiplicity $m$ imposes
the first $m$ Taylor conditions, starting with the value.
For $Q-k>2g-2$, Serre duality gives $H^1(X,\mathcal L(-D))=0$,
so restriction to the length-$k$ divisor is onto. Remainders modulo
the local monic polynomials defining the moving divisor give smooth
coordinates for this restriction even at multiple roots, by the
Cauchy integral formula. Thus the span projection gives a smooth
continuation through collisions at the large degrees used here. For well
separated points it can be replaced by the sum of individual normalized
occupations, as shown below. We do not continue that sum through collisions.

We use the notation $\rapid$ for a bound $C_m L^{-m}$ for every $m$.
All estimates for a fixed number of pins allow arbitrary flat twists.

\subsection{Local coordinates and the planar model}

For the proof of the gap we also allow sequences of smooth positive
bundle metrics whose curvature is $-i b_L\,\dd A$, where $b_L\to1$
uniformly with all physical derivatives. In this auxiliary setting the
degree need not equal $L^2$. All limits below hold along every such
sequence. The measures and cotangent metric are still those of $X$.

Use rescaled holomorphic coordinates centered at $x$, with
$\dd\mu=(1+o(1))\,\dd^2z/\pi$ on fixed disks, equal at the origin.
In a holomorphic frame with $|e|^2=\exp(-\phi)$ take
$\phi(0)=0$ and suppress the pure holomorphic and antiholomorphic
Taylor terms to any fixed required order. Then
$\phi\to |z|^2$ on bounded sets with all the required derivatives.
One precise choice uses a local solution of the Poisson equation for
$\phi$ on disks of slowly growing radius, removing the harmonic part by
changing frame. Indeed, choose radii tending to infinity slowly enough
that the curvature density differs from the planar one by $o(1)$
even after multiplication by the radius squared. Solve for the
difference from $|z|^2$ with zero boundary data, use the maximum principle
and interior estimates, and subtract the indicated finite Taylor terms.
Coordinates can be taken from finitely many reference charts, translated,
rotated and rescaled. On bounded physical sets the changes of centered
coordinates tend, with derivatives, to rigid motions. Changes of
normalized frames tend up to constant phases to the corresponding
magnetic translations. This follows from their log moduli and the
Cauchy--Riemann equations. Measurable choices of these data suffice.

Write $u_j(x)\in U$, $v_p(x)\in V$ for the representing vectors of
\[
 f e\longmapsto \sqrt{j!}\,[z^j] f,\qquad
 h e^2\dd z\longmapsto \sqrt{p!/2^p}\,[z^p]h.
\]
In particular $u_0$ and $v_0$ give exact resolutions of the identity
with measures $\dd\mu$ and $2\dd\mu$. The identity
\begin{equation}\label{eq:exactjets}
 T^* v_p(x)=
 \sum_{\substack{i<j\\ i+j=p+1}}
 (j-i)\sqrt{\frac{p!}{2^p i!j!}}\ u_i(x)\wedge u_j(x)
\end{equation}
holds \emph{exactly}, including on a curved surface. We write
$B_p(x)=b(T^*v_p(x))$. In particular
\begin{equation}\label{eq:energy}
 \langle\psi,H\psi\rangle=2\int_X\|B_0(x)\psi\|^2\,\dd\mu(x).
\end{equation}

\begin{lemma}\label{lem:bergman}
The Bergman projectors $B$ onto $U$ and $B_V$ onto $V$, in unitary
frames and relative to their respective measures, have kernels bounded
with any fixed number of physical covariant derivatives by
$C_m(1+d(x,y))^{-m}$ for all $m$.
In the holomorphic coordinates above the kernels converge on bounded
sets with derivatives to the reproducing kernels $\exp(z\bar w)$
and $\exp(2z\bar w)$, using the corresponding Gaussian weights.
In particular each fixed list of jets at a point is asymptotically
orthonormal within its space, uniformly in the point.
\end{lemma}

\begin{proof}
Here are details to make the uniformity in the auxiliary metrics explicit.
The integrated Bochner--Kodaira identity on bundle-valued $(0,1)$-forms
\cite[Chapter~VIII, Theorem~4.5 with Remarks~4.6 and~4.8]{Demailly} gives $\|\bar\partial^* u\|^2\ge c\|u\|^2$ with $c>0$ independent of
the surface in the sequence for all sufficiently large $L$. Indeed,
identify these forms with $(1,1)$-forms with the additional factor
$K_X^{-1}$. The curvature of the twisting line in that identity is at
least a positive constant times physical area, since the contribution of
$K_X^{\pm1}$ is $O(L^{-2})$. Thus
$D=\sqrt 2(\bar\partial+\bar\partial^*)$ has a uniform gap about zero
apart from its kernel, by equality of the positive singular spectra.
Its kernel is precisely the holomorphic space in degree zero.
Take an even smooth function supported inside that gap and equal to
one at zero. The Fourier formula for this function of $D$ gives
operator norm decay faster than any power between separated sets:
the propagator has bounded speed since the symbol of $D$ is bounded
on unit covectors (equivalently, use the energy inequality with a moving
Lipschitz cutoff), and the Fourier transform has rapidly decreasing tails.
Bounded evaluation of each jet on a unit disk follows by the Cauchy
estimate in the frames above. Represent these evaluations on local
holomorphic sections by bounded $L^2$ test sections supported on the
disk. Pairing two such sections against the projector proves the
pointwise bounds, also for derivatives.

For the scaling limit, functions of bounded global norm form a normal
family in the frames above. Every local limit has planar norm bounded
by the liminf of those norms, by exhaustion. Conversely a fixed planar
polynomial times a cutoff at radius $R$ can be projected to the
holomorphic space with $L^2$ error bounded by a constant times its
$\bar\partial$ norm. This follows from the same spectral gap. For fixed
$R$ the latter norm tends to its Gaussian counterpart, which tends
to zero as $R\to\infty$. The correction is holomorphic on the inner
disk, so its jets there are controlled by the norm error. Since
polynomials are dense in the planar space, the squared norms of all
finite linear combinations of evaluations converge, by testing in both
directions. Polarization and the Cauchy estimates give the claimed kernel
convergence. This argument applies along every sequence of centers and
twists.
\end{proof}

\section{Transferring a local inequality}\label{sec:transfer}

We prove the following in this and the next section, including the auxiliary
metrics just described.
\begin{theorem}\label{thm:gap}
On the entire fermionic Fock space, for all sufficiently large $L$,
\[
                        H^2\ \ge\ \tfrac1{25}H .
\]
For the original field the threshold is uniform over the indicated
metrics and twists. For the auxiliary metrics the bound is eventual
along each sequence with $b_L\to1$ as above.
\end{theorem}
The input from \cite{gap} is a finite list of inequalities for planar
coefficients. The main issue in using them on a surface is the meaning
of approximation. Even a tiny absolute error on the two-, three- or
four-particle sector can become large after lifting to the full Fock
space. We estimate errors with a distinguished interacting pair on
each side. We also keep exact the relations between wedged vectors
in the finite positivity test.

Put $J_2=-T^*$, $G=J_2^*J_2$ on $V$, and define
\[
 W_s:V\otimes\bigwedge\nolimits^{s-2}U\to\bigwedge\nolimits^s U,
 \qquad W_s(v\otimes w)=J_2v\wedge w,\quad s=2,3,4 .
\]
The sign agrees with \cite[eq.~(9)]{gap}.
For an operator $D$ on the source of $W_s$ set
$\mathcal E_s(D)=\mathsf L_s(W_s D W_s^*)$.
We use the abbreviations
\[
 C_3=W_3^*W_3-G\otimes 1,\qquad
 W_{22}=W_4(1\otimes J_2).
\]
Normal ordering gives
\begin{equation}\label{eq:square}
 H^2=\mathcal E_2(G)+\mathcal E_3(C_3)+
                \mathsf L_4(W_{22}W_{22}^*).
\end{equation}
Indeed the term with no contraction is the sum over ordered pairs
of rows of the square of their joint annihilation. On two particles
the square is $J_2 G J_2^*$, while on three particles $H=W_3 W_3^*$.
Subtract the lifted two-body square there to obtain the middle term.
This is the normal ordering of \cite[Lemma~2.1]{gap} with the Gram
factor retained.

\subsection{A norm that controls the lift}
Use the identity resolutions of Lemma~\ref{lem:bergman} in each tensor
slot, extending an exterior operator by zero on the orthogonal complement
in the ordinary tensor product. A kernel is then evaluated between
tensor products of point evaluation vectors. One slot of type $V$ is
distinguished on both sides. For either of the two distinguished
variables, take the supremum in that variable of the integral of
the absolute kernel over \emph{all} other variables, including the other
distinguished variable. Write $\mathfrak n(D)$ for the larger number.
Measures here and below include the factor two for each $V$ slot.
All absolute values of kernels are taken in unit frames.

\begin{lemma}\label{lem:lift}
For $2\le s\le4$ and every $\psi$,
\[
 |\langle\psi,\mathcal E_s(D)\psi\rangle|
 \le C_s\mathfrak n(D)\,\langle\psi,H\psi\rangle
\]
with constants independent of the sector and the volume.
\end{lemma}
\begin{proof}
Insert the resolutions on both sides of $D$. The annihilator associated
with an input vector at $(x,y_1,\ldots,y_{s-2})$ is, up to a fixed factor
and sign, $a(u_0(y_{s-2}))\cdots a(u_0(y_1))B_0(x)$.
The extra factors have uniformly bounded norms by the fermionic
relations and Lemma~\ref{lem:bergman}. Bound the product of the two
remaining norms by half the sum of their squares and use
\eqref{eq:energy}.
\end{proof}

Call a family of such kernels localized if for every $m$ it is bounded
by $C_m(1+\operatorname{diam})^{-m}$, using the diameter of the union
of \emph{all} arguments. This definition also applies to kernels
between different tensor products. A localized kernel converging to zero
on every fixed rescaled ball uniformly in its center has
$\mathfrak n=o(1)$: physical balls of radius $r$ have volume at most
$C(1+r)^2$, so a common integrable tail is available. Its ordinary
operator norm tends to zero as well by the Schur test. Composition
along at least one shared variable preserves localization, provided the
factors together connect all arguments. Indeed the diameter is bounded
by the sum of the diameters along the connecting chain, and one can
reserve a summable power for each integration. The same observation
and dominated convergence give the local limit of such compositions.

Our applications use two kinds of localized kernels.
\begin{enumerate}[label=(\alph*)]
\item Rank-one tensors made from finitely many jets at a common $x$,
integrated in $x$, are localized by Lemma~\ref{lem:bergman}. Their
limits are obtained by integrating the translated planar jets.
In each integrand the two vectors have the same total rotation weight
and bundle phase, counting a $V$ slot as two charges with one
cotangent factor. Thus the limiting kernels are independent of
arbitrary choices of phase and tangent direction at the centers.
The convergence follows first on bounded configurations by the
coordinate transitions described above and then by the uniform tails.
\item The map $J_2$ is localized: its value on $v_0(x)$ is
$-u_0(x)\wedge u_1(x)$. In particular $G$ is localized. In $C_3$
the disconnected contraction cancels. More explicitly the two terms
left are the compressions of minus the swaps of the spectator with
the first and with the second member of the pair, using the isometric
inclusion of wedges into tensors. Each contains a kernel factor joining
the two pair centers and one joining each spectator to the opposite
center. These terms are localized, with their planar limits. The same
argument works when a $V$ slot is replaced on both sides of an
already localized kernel by $J_2$ and $J_2^*$.
\end{enumerate}

\subsection{Planar averaging}
In the plane a slot of charge $m=1,2$ is the holomorphic Gaussian
space for $m e^{-m|z|^2}\dd^2 z/\pi$. Its normalized monomials in
$Z=\sqrt m\,z$ are $Z^j/\sqrt{j!}$. Formula~\eqref{eq:exactjets}
identifies $J_2$ with the injection obtained by placing the relative
coordinate of a pair in oscillator level one. Indeed in normalized
electron variables $Z_1,Z_2$ its image of level $p$ is
\[
 \frac{Z_1-Z_2}{\sqrt2}
 \frac{((Z_1+Z_2)/\sqrt2)^p}{\sqrt{p!}} .
\]
Thus $G$ has planar limit the identity. On the surface
\begin{equation}\label{eq:frames}
 \|G-1\|=o(1),\qquad
 \left\|2\int |v_p(x)\rangle\langle v_p(x)|\,\dd\mu(x)-1\right\|=o(1)
\end{equation}
for each fixed $p$. To see the second assertion, and its version for
several slots, make the following observation.

For charges $m_j$ of sum $m$, take the center oscillator coordinate
$\sum_j\sqrt{m_j/m}\,Z_j$ and orthogonal relative coordinates.
In these coordinates a simultaneous magnetic translation by $x$
is the displacement by $\sqrt m\,x$ in the center oscillator alone.
Averaging a rank-one matrix of finite oscillator vectors with measure
$m\,\dd^2x/\pi$ gives the identity on the center times the partial
trace over the center. In fact, for the one-mode displacement
$D_a f(Z)=e^{Z\bar a-|a|^2/2} f(Z-a)$ the integral
of $D_a |i\rangle\langle j|D_a^*$ commutes with displacements.
Its boundedness follows from the Schur test on the coherent kernels
(polynomials times Gaussians), and its vacuum entry is $\delta_{ij}$
by Gaussian integration. Irreducibility follows, for example, by
commuting with the two infinitesimal generators on smooth vectors:
their annihilation combination has kernel the vacuum line, whose
translates span. This proves the observation. All identities involving
these infinite integrals may equivalently be tested between coherent
vectors. The localized-kernel argument now proves \eqref{eq:frames}.
Consequently
\begin{equation}\label{eq:jetenergy}
 2\int\|B_p(x)\psi\|^2\,\dd\mu(x)
       \le (1+o(1))\langle\psi,H\psi\rangle
\end{equation}
by positivity of the lift, with the analogous lower bound.

We use the following relative-coordinate vectors. The notation
``at $x$'' means that normalized monomials are replaced by $v_p(x)$
or $u_j(x)$ in the respective slots, linearly, with the usual normalized
antisymmetrization for exterior slots. This is a linear substitution,
not an orthonormalization.
\begin{itemize}
\item In $V\otimes U$ let $\xi_z$ have center in the vacuum and
relative monomial of degree $z$ in
$(Z_1-\sqrt2 Z_2)/\sqrt3$. Define
\[
 R_z=3\int|\xi_z(x)\rangle\langle\xi_z(x)|\,\dd\mu(x).
\]
\item In $V\otimes\bigwedge^2 U$ take first the relative coordinate
of the two electrons $(Z_2-Z_3)/\sqrt2$ at odd level $r$.
Couple the two charge-two centers by using
$(Z_1-(Z_2+Z_3)/\sqrt2)/\sqrt2$ at level $D-r$.
The center is in the vacuum. Denote this vector by $w_{Dr}$,
where $1\le r\le D$ is odd. For a matrix $M$ on these $r$ indices put
\[
 R_D[M]=4\int\sum_{r,s} M_{rs}
       |w_{Dr}(x)\rangle\langle w_{Ds}(x)|\,\dd\mu(x).
\]
Here the square brackets distinguish this four-particle notation.
For $r=1$ one has exactly $w_{D1}(x)=(1\otimes J_2)\zeta_D(x)$,
where $\zeta_D$ in $V\otimes V$ has relative level $D-1$ and
center vacuum. This follows from \eqref{eq:exactjets}.
\end{itemize}

In the plane these integrals give the indicated relative blocks tensored
with the center identity. In particular
$4\sum_{D=1}^{23}\int|\zeta_D(x)\rangle\langle\zeta_D(x)|\,\dd\mu(x)$
on the surface defines a positive operator $A$ whose planar limit is a
projection. Localization of $A^2-A$ gives $\|A^2-A\|=o(1)$ and
$A\le (1+o(1))1$. Thus, with $\chi_{rs}=\delta_{r1}\delta_{s1}$,
\begin{equation}\label{eq:fourlower}
 \mathsf L_4(W_{22}W_{22}^*)\ge
 (1-o(1))\sum_{D=1}^{23}\mathcal E_4(R_D[\chi]).
\end{equation}
The right-hand sum without the prefactor is bounded by a constant
times $H$ by Lemma~\ref{lem:lift}. This step avoids ever estimating
an error on two independently moving pairs by a volume-dependent bound.

\subsection{The three-body tail}
The planar kernel of $C_3$ is
\begin{equation}\label{eq:planarC}
 \sum_{z\ge0} q_z R_z,\qquad q_z=(3z-1)(-1/2)^z .
\end{equation}
Indeed the compression of the swap of the last two electrons fixes
the center and acts on the two relative coordinates by an orthogonal
reflection with diagonal entries $1/2,-1/2$ and off-diagonal entries
of modulus $\sqrt3/2$. Its diagonal entry on levels $(1,z)$ is
$\frac12(-1/2)^z+\frac{3z}{4}(-1/2)^{z-1}$, with the second term
absent at $z=0$. Multiply by $-2$ for the two swaps. The sectors
$z=0,1,3$ disappear after $W_3$ even in the surface jet formula:
the planar relative alternating polynomial would be divisible by
the three-variable Vandermonde of degree three, with a symmetric
translation-invariant quotient of degree $z-2$. There is none of
degree $-2,-1,1$. The same finite wedge relations hold under the
linear jet substitution by \eqref{eq:exactjets}.

The expansion \eqref{eq:planarC} converges in the kernel norm
$\mathfrak n$. Indeed the absolute overlap of a translated oscillator
of level $p$ with a point evaluation is
$e^{-|a|^2/2}|a|^p/\sqrt{p!}$ for scaled displacement $a$.
Its integral is at most $C(p+1)$ by Cauchy--Schwarz with weight
$(1+|a|^2)^{-2}$ and the Gaussian second and fourth moments.
Expand $\xi_z$ in $z+1$ products with coefficients bounded by one.
Integrate first the three free variables, then the center against
the remaining overlap. This bounds $\mathfrak n(R_z)$ by a fixed
polynomial in $z$. For each fixed cutoff $J$ the surface kernel of
$C_3-\sum_{z=0}^J q_z R_z$ is localized, with limit the planar
remainder. Truncating physical distances and using uniform convergence
on bounded sets bounds the limsup of its kernel norm by that of the
planar remainder. We can therefore first take $L\to\infty$ and then
$J\to\infty$ in this estimate.

For fixed $z$, the squared norm of the annihilator for $W_3\xi_z(x)$
on $\psi$ is at most $(1+o(1))\sum_{p=0}^z\|B_p(x)\psi\|^2$
by Cauchy--Schwarz on the unit coefficient vector and the norm of each
spectator annihilator. Keeping the negative terms above level 15 and
using \eqref{eq:jetenergy} gives the form bound
\begin{equation}\label{eq:threetail}
 \mathcal E_3(C_3)\ge \sum_{z=0}^{15}q_z\mathcal E_3(R_z)
      -\left(\tfrac{61}{4096}+o(1)\right)H .
\end{equation}
Here $\tfrac32\sum_{z\ge17,\ z\ {\rm odd}}(z+1)(3z-1)2^{-z}=61/4096$.
The two successive limits above suffice for the $o(1)$, by taking
the limsup of the loss divided by the energy over all positive-energy
vectors. On zero-energy vectors all terms vanish.

\section{Positive squares on a curved surface}\label{sec:certificate}

We specify exactly which arithmetic statements of \cite{gap} we use.
Use the seven integer rows of its Appendix A.1. In a row with entries
$t,\ell,a_{pj}$, suppressing the row index $\rho$, take exactly
the oscillator normalization of \cite[eq.~(39)]{gap}:
\[
 \lambda=\frac{\ell}{10^7},\qquad
 \alpha_{pj}=\frac{a_{pj}}{10^7}
       \sqrt{\frac{2^{p-t}\,t!\,(p+j-t)!}{p!\,j!}} .
\]
Here $0\le p\le7$, $0\le j\le8$, $0\le p+j-t\le8$, with omitted
entries zero. For example $\alpha_{1,5}=751659\sqrt{12}/10^7$ in the
first row. The coefficients need not be rational.
For each row form
\[
 F_\rho(x)=\lambda_\rho B_{t_\rho}(x)+
 \sum_{p,j}\alpha^\rho_{pj}
   a(u_{p+j-t_\rho}(x))^* a(u_j(x)) B_p(x).
\]
The common sign change from using $T^*$ instead of $J_2$ has no effect
on a square. Put $\mathcal K=2\int\sum_\rho F_\rho^* F_\rho\,\dd\mu$.
We order this positive operator by the number of annihilations.

Suppress $x,\rho$ and write $c_j=a(u_j)$,
$i=p+j-t$, $l=q+h-t$, $O_{pjl}=c_l c_j B_p$.
The two-, three- and four-body terms from a single square are respectively
\begin{align}
 &\lambda^2 B_t^* B_t,\nonumber\\
 &\sum_{pj}\lambda\alpha_{pj}
      \big((c_i B_t)^* c_j B_p+(c_j B_p)^* c_i B_t\big)
     +\sum_{pj,qh}\alpha_{pj}\alpha_{qh}
       \langle u_i,u_l\rangle(c_j B_p)^* c_h B_q,
       \label{eq:rows}\\
 &-\sum_{pj,qh}\alpha_{pj}\alpha_{qh} O_{pjl}^*O_{qhi}.
       \nonumber
\end{align}
Only the middle contraction uses orthogonality. Replacing its inner
product by $\delta_{il}$ costs $o(1)H$ in form sense after integration,
by Lemma~\ref{lem:bergman}, Cauchy--Schwarz and \eqref{eq:jetenergy}.

To define the finite matrices, read the last two lines as matrices
on $V\otimes U$ and $V\otimes\bigwedge^2 U$ in the planar model
\emph{before} wedging: $c_j B_p$ uses the vector $v_p\otimes u_j$,
and $O_{pjl}$ uses $v_p\otimes(u_j\wedge u_l)$, up to the same sign.
Use the Kronecker delta in the middle line and sum over rows.
Take the partial trace over the center oscillator. In the three-body
case the result is diagonal in the relative level, with entries $e_z$
for $0\le z\le15$. In the four-body case it consists of matrices $E_D$
on the $r$ indices of $w_{Dr}$ for $1\le D\le23$. Indeed the two
indices in a matrix entry have equal total degree, $p+j=q+h$ for
the contraction and $p+j+l=q+h+i$ for the last line, and tracing
keeps equal center powers. The relative axes in
Section~\ref{sec:transfer} use exactly the changes of variables
of \cite[eqs.~(13), (20), (23), (25)]{gap}: the relative axes are
$uX-\sqrt{1-u^2}Y$ with $u=1/\sqrt3$ in the first case
and $u=1/\sqrt2$ at each of the two steps in the second.
Passing from an ordered antisymmetric tensor to the wedge basis
accounts for the $\sqrt2$ in its equation (23).

Let $\mathcal W_D$ have columns $W_4w_{Dr}$ in the planar model
at the origin. The finite arithmetic input is
\begin{align}
 \eta&=\sum_\rho\lambda_\rho^2=93527408868499/10^{14},
 \qquad \epsilon_0=3/10^6,\nonumber\\
 e_z&\le\tfrac32 q_z\quad(0\le z\le15,\ z\ne0,1,3),\label{eq:arithmetic}\\
 \mathcal W_D(2\chi-E_D+\epsilon_0\,1)\mathcal W_D^*
 &\ge0 \qquad (1\le D\le23).\nonumber
\end{align}
These are \cite[eqs.~(21), (28), (38) and Appendix A]{gap}.
For the last line, the certificate there has the Gram matrix
$\mathcal W_D^*\mathcal W_D$ on both sides of the middle matrix.
Its range equals the range of $\mathcal W_D^*$, giving precisely the
inequality displayed here.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
By the averaging computation, the two planar partial traces enter the
integrated square with coefficients $2/3$ and $2/4$, respectively.
More precisely, with a two-sided form error bounded by $o(1)H$,
\begin{equation}\label{eq:curvedK}
 \mathcal K=\eta H+
 \tfrac23\sum_{z=0}^{15}e_z\mathcal E_3(R_z)
 +\tfrac12\sum_{D=1}^{23}\mathcal E_4(R_D[E_D])+o(1)H.
\end{equation}
For the two-body term this is \eqref{eq:frames}. For each other term
subtract the proposed right-hand kernel \emph{before} applying $W_s$.
Both kernels are integrated finite jets and localized. The planar
averaging identity makes the difference tend to zero locally, so
Lemma~\ref{lem:lift} gives the asserted error. This explains why
translation symmetry of the finite system is unnecessary.

The last line of \eqref{eq:arithmetic} survives pointwise under jet
substitution. In fact, on the finitely many one-electron modes in that
line send the normalized monomial of degree $j$ to $u_j(x)$.
Its fourth exterior power sends the columns of $\mathcal W_D$ exactly to
$W_4w_{Dr}(x)$ by \eqref{eq:exactjets}. Thus conjugation gives the
positive inequality on the actual wedged images, even if they have
linear relations. Integrating, lifting and using \eqref{eq:fourlower},
we obtain
\[
 \mathsf L_4(W_{22}W_{22}^*)\ge
 \tfrac12\sum_{D=1}^{23}\mathcal E_4(R_D[E_D])
 -\tfrac{\epsilon_0}2\sum_{D=1}^{23}\mathcal E_4(R_D[1])-o(1)H .
\]
For a fixed $D$ the coefficient rows of the $w_{Dr}$ in the
uncoupled normalized planar basis are orthonormal. Apply this contraction
to the list of Fock vectors $c_l c_j B_p\psi$ indexed by
$p+j+l=D,\ j<l$. The sum of squared norms over $r$ is at most
$(1+o(1))\sum_{p+j+l=D,\,j<l}\|B_p\psi\|^2$. This uses only
$\|c_l\|,\|c_j\|\le1+o(1)$, and no orthogonality of the actual jets.
There are $\lfloor(D+1)^2/4\rfloor$ triples.
By \eqref{eq:jetenergy} the allowance is at most
$(1222\epsilon_0+o(1))H$, since these counts sum to $1222$ and
$\frac12 R_D[1]$ uses measure $2\dd\mu$.

Finally $\mathcal E_2(G)\ge(1-o(1))H$ by \eqref{eq:frames}.
Use \eqref{eq:arithmetic} in \eqref{eq:threetail}, discarding the
three null sectors as justified after \eqref{eq:planarC}.
Combining with \eqref{eq:square} and \eqref{eq:curvedK} gives
\[
 H^2\ge\mathcal K+
 \left(1-\eta-\tfrac{61}{4096}-1222\epsilon_0-o(1)\right)H .
\]
The constant before the error is $4616733319001/10^{14}>1/25$.
This proves the assertion.
\end{proof}

\section{Pinning an arbitrary fixed number of zeros}\label{sec:pins}

\begin{theorem}\label{thm:pins}
For fixed $k$ there is $\delta_k>0$ such that
$H_D^2\ge\delta_k H_D$ for all sufficiently large $L$, all divisors of
degree $k$, all flat twists and all particle numbers.
For points at pairwise distance bounded below by a fixed positive
number in physical units, the conclusion holds also for the sum of
individual normalized point occupations in place of $\dd\Gamma(\Pi_D)$,
with a possibly smaller constant.
\end{theorem}

There are two issues. First, the metric on the space of sections with
prescribed zeros is singular if we divide out the zeros. Uniform
equivalence of two one-electron norms alone would cost a factor
exponential in the number of electrons. We control the determinant
instead. Second, hard constraints have to be replaced by finite
energies. The estimates below do not depend on the separation of
points for the span projector.

\subsection{The constrained Hamiltonian}

Put $U_D=H^0(X,\mathcal L(-D))$ and let $P_0$ project onto its Fock
space inside that of $U$. The compression $P_0 H P_0$ on this space is
the pair Hamiltonian for $\mathcal L(-D)$ with its singular metric
$h_0$ induced by the inclusion. Locally this metric is the old metric
multiplied by the squared modulus of a defining function for $D$.
Indeed the Wronskian of $af,ah$ is $a^2$ times that of $f,h$.
This also gives the correct induced metric $h_0^2$ on the line part
of the output of $T$.

For a large number $R$ independent of $L$, smooth the metric inside
coordinate disks of physical radius comparable to $R$ centered at each
point of $D$. Use the rescaled charts from Section~\ref{sec:model}.
For $R/L\to0$ these disks lie in the coordinate charts, whose
available physical radii are bounded below by a fixed multiple of
$L$. Only coordinates are used for the smoothing.
Choose a smooth radial function $\sigma$ on the plane, equal to
$|z|^2$ near zero, positive off zero, at most one and equal to one
outside the unit disk. Set
\[
  w=\prod_{p\in D}\sigma(z_p/R),\qquad h_R=h_0/w,
\]
extending each factor by one and repeating it according to multiplicity.
The quotient is a smooth positive metric even with intersecting disks.
In the log of each metric factor the singular logarithms cancel
locally, and off the point $\log|z_p|^2$ is harmonic.
Thus the scalar curvature density of this line, relative to the
original magnetic field, differs from one by $O_k(R^{-2})$
with physical derivatives of order $j$ bounded by $C_{k,j}R^{-2-j}$
for the difference, when $R\ll L$. The same estimates hold for a
sequence $R\to\infty$ with $R/L\to0$.

For a sufficiently large \emph{fixed} $R$ and all sufficiently large
$L$ the gap bound of Theorem~\ref{thm:gap} holds for this smooth metric,
and the on-diagonal evaluation norms in both the input and pair output
spaces are bounded by two. Otherwise choose arbitrarily large bad
$R$ and then bad $L\ge R^2$ tending to infinity. This contradicts
Theorem~\ref{thm:gap} and Lemma~\ref{lem:bergman} for the resulting
auxiliary sequence. Fix such an $R$.

In the smooth norm on $U_D$ write $M$ for the Gram operator of the
singular norm, the compression of multiplication by $w$. It satisfies
\begin{equation}\label{eq:gramdet}
  0<c_{k,R}1\le M\le1,\qquad \Tr(1-M)\le C_{k,R}.
\end{equation}
In fact the trace bound follows by integrating the diagonal evaluation
bound over the union of the smoothing disks. For the lower bound delete
disks of a small fixed radius $\rho$ about the points. The evaluation
bound shows that these disks contain at most half the squared norm
of any unit section if $Ck\rho^2<1/2$. On the complement each factor
of $w$ has a positive lower bound depending only on $\rho,R$.
The same reasoning applies to the compressed weight $w^2$ on
$H^0(X,\mathcal L(-D)^2\otimes K_X)$, with the square here denoting
the tensor square of the reduced line. In particular the output norm
is bounded below uniformly. By \eqref{eq:gramdet} and
$-\log t\le (1-t)/c_{k,R}$ on $[c_{k,R},1]$ the determinant of $M$
is bounded below by a positive constant. Every eigenvalue of every
exterior power of $M$ lies between this bound and one.

For clarity, the linear map whose squared norm gives the energy on
$\bigwedge^n U_D$ is the alternating sum selecting two slots,
applying $T$ to them and retaining the remaining $n-2$ slots in
their original order. On decomposable vectors the sign of term
$i<j$ is $(-1)^{i+j-3}$. This map is independent of the metrics,
as is its kernel. The preceding estimates bound the singular
output norm from below by a constant times the smooth output norm,
including all spectator slots. Distance to the kernel in the smooth
domain norm dominates distance in the singular norm. The smooth gap
therefore proves, on $\ran P_0$,
\begin{equation}\label{eq:constraint}
 P_0 H P_0\ge c_k (P_0-P),
\end{equation}
where $P$ is the orthogonal projection onto the constrained zero modes
in the sector in question, in the original physical metric. For
$n<2$ the constrained interaction is identically zero.

\subsection{Removing the hard constraint}

Let $C\psi$ be the column $B_0(x)\psi$ in
$L^2(2\dd\mu;\text{Fock})$. Delete from $B_0$ all terms containing
an annihilator from $U_D^\perp$ and denote the resulting column by
$C_0$. Then
\[
                         \|C-C_0\|\le C_k .
\]
To see this, write $B_0$ as the product of the annihilators for
$u_0(x)$ and $u_1(x)$, and telescope the two replacements by their
projections. The undeleted factors have bounded norm. For $j=0,1$
we have $\int\|\Pi_D u_j(x)\|^2\dd\mu(x)\le Ck$, since
$\rank\Pi_D\le k$ and the integrated jet frame is bounded by
Lemma~\ref{lem:bergman} and the Schur test. The latter follows by
applying that test to the Gram kernel of the analysis operator.
This proves the column estimate without summing over the electrons.

We have $CP_0=C_0P_0$ and $C_0$ intertwines the two vacuum
projections for the pin modes. Projecting the output of $C$ onto
that vacuum gives
\[
 \|CP_0\psi\|\le \|C\psi\|+C_k\|(1-P_0)\psi\|.
\]
For $\psi\perp\ran P$, \eqref{eq:constraint} now bounds
$\|\psi\|^2$ by a constant times $\|C\psi\|^2+\|(1-P_0)\psi\|^2$.
The second term is bounded by the expectation of $\dd\Gamma(\Pi_D)$.
This proves the first assertion. For separated points the Gram
matrix of the normalized evaluations has a uniform lower bound.
Along any sequence split the points, after passage to a subsequence,
into clusters at bounded mutual distances with distances between
clusters tending to infinity. Different clusters become orthogonal.
Within a cluster the limiting planar evaluations at distinct points
are independent by polynomial interpolation. Hence the sum of the
individual normalized projectors dominates a fixed positive multiple
of $\Pi_D$ and has the same kernel. This proves Theorem~\ref{thm:pins}.
\hfill\qed

\section{Zero modes as a bundle over fluxes and pins}\label{sec:statebundle}

We keep track of a line factor in the bundle of states. It contributes
$-N$ to a degree measured by moving one pin, even on the sphere.
The other contribution depends on the genus and cancels when one
electron is removed at fixed magnetic field.

Write $J=\operatorname{Pic}^0(X)$ for the torus of flat twists.
Use the Poincar\'e bundle trivialized at a fixed $o\in X$, and denote
by $\mathcal L_\xi$ the magnetic line twisted by $\xi\in J$.
This choice is compatible with flux coordinates on the cover of $J$
by harmonic forms, using large gauge transformations equal to one
at $o$. Indeed holonomy around a cycle determines the flat twist,
and evaluation at $o$ fixes the remaining constant gauge.
Write $\theta$ for the integral principal polarization on a Picard torus,
invariant under translations in cohomology. In a symplectic integral
basis its representative in period coordinates of period one is
$\sum_{j=1}^g\dd u_j\wedge\dd v_j$.
The sign here uses the complex orientation of the Jacobian.

Let $D=x_1+\cdots+x_k$ be the effective pin divisor, with multiplicity.
Over $J\times X^k$ let $E_{N,k}$ have fiber the common zero space in
$\bigwedge^N H^0(X,\mathcal L_\xi)$ of the interaction and the pin
penalty. Put
\[
 A(\xi,x_1,\ldots,x_k)=[\mathcal L_\xi(-D)]
       \in\operatorname{Pic}^{Q-k}(X),
 \qquad
 \eta_j=\operatorname{pr}_j^*[\mathrm{pt}],
\]
where $\operatorname{pr}_j$ projects onto the $j$th pin and
$\int_X[\mathrm{pt}]=1$.

\begin{proposition}\label{prop:statebundle}
For $N>2g-1$ and $Q=3(N+g-1)+k$, $E_{N,k}$ is the pullback of
a bundle on $J\times\operatorname{Sym}^k X$, including the diagonals.
Its rank is $r=3^g$ and
\begin{equation}\label{eq:statech}
 \frac{1}{r}\ch(E_{N,k})
   =\exp\!\left(-N\sum_{j=1}^k\eta_j-\frac13 A^*\theta\right).
\end{equation}
At fixed flux the bundle is a holomorphic subbundle of the constant
many-particle space, with the physical Berry connection as its Chern
connection. On moving one pin over $X$ with the others fixed,
\begin{equation}\label{eq:pindegree}
 \int_X\frac{i}{2\pi r}\tr F=-N-\frac{g}{3},
 \qquad F=\nabla^2.
\end{equation}
On the flux torus alone the normalized Chern character is
$\exp(-\theta/3)$.
\end{proposition}

\begin{proof}
In a common local holomorphic frame the antisymmetric wave function
has only odd powers of the difference coordinate of a pair, at fixed
midpoint. The zero condition for the first normal jet therefore imposes
order at least three along that pair diagonal. Vanishing of the jet
in the quadratic form implies pointwise vanishing by smoothness.
The kernel of the second quantization of an orthogonal projector
is the exterior power of its one-particle kernel. The pin condition thus
imposes the divisor $D$ in each electron coordinate, also for confluent
jets. These multiplicities add as Cartier divisors, since the pair
diagonals and the individual pin conditions have distinct irreducible
components. Consequently the space is naturally the alternating
space of sections of
\[
  (\mathcal L_\xi(-D))^{\boxtimes N}
       \left(-3\sum_{a<b}\Delta_{ab}\right)
       \quad\text{on }X^N .
\]
The inclusion into the physical space uses the canonical ideal
inclusions. They are holomorphic in the pin variables, by the universal
effective divisor on $X\times\operatorname{Sym}^k X$.
In particular interchanging the pins acts as the identity on the common
physical fiber.

For a normalized family of reduced lines of degree $Q-k$, the
completely filled Laughlin direct image $\mathcal V$ has rank $3^g$ and
$\ch(\mathcal V)=3^g\exp(-\theta/3)$ by Klevtsov and Zvonkine
\cite[Propositions 1.7--1.8 and Theorems 1--2]{KZbundle}.
Here their parameters are $b=3$ and $p=0$, with the sign
linearization on electron permutations. The vanishing and base change
in that result identify the direct image fiberwise. For the analogous
fixed-flux construction with a simple zero per marked point see
Dupont and Klevtsov \cite[Propositions 2.2--2.3 and Theorem 2]{DKpins}.
The symmetric-power calculation on p.~9 there takes both counts above
$2g-1$. To allow every fixed $k$, we use the normalized direct image
from \cite{KZbundle} and the pullback below.
For genus zero one may directly divide by the
cubic Vandermonde and all the pin factors in homogeneous coordinates.
At the indicated degree this leaves only a constant.

To apply the normalized formula jointly, restrict the family
$\mathcal L_\xi(-D)$ to $o$ in the electron variable.
Up to a fixed one-dimensional space this restriction is the line
$\mathcal T=\bigotimes_j\operatorname{pr}_j^*\mathcal O_X(-o)$ on the parameters.
By the defining property of the normalized Picard family, the reduced
line is its pullback along $A$ tensored by $\mathcal T$ from the base.
Each electron contributes one such factor. Thus
$E_{N,k}\simeq A^*\mathcal V\otimes \mathcal T^{\otimes N}$, giving
\eqref{eq:statech}. The constant rank and the holomorphic inclusions
give the subbundle assertion at fixed flux. Orthogonal projection of
the trivial connection is metric compatible and has the prescribed
$(0,1)$ part, hence is its Chern connection.

For clarity, let $s_j,t_j$ be the pullbacks of the period coordinates
under the Abel--Jacobi sum of the pins, locally modulo periods.
In the same coordinates for flux and pins the class in
\eqref{eq:statech} uses
\[
 A^*\theta=\sum_{j=1}^g
   (\dd u_j-\dd s_j)\wedge(\dd v_j-\dd t_j).
\]
Thus the mixed terms in $-A^*\theta/3$ have coefficient $+1/3$
in front of $\dd u_j\wedge\dd t_j+\dd s_j\wedge\dd v_j$.
This sign follows from subtracting the divisor, independently of
the convention for the mixed class in \cite[eq.~(26)]{DKpins}.

Along the moving coordinate $A$ is a translate of the negative
Abel--Jacobi map. Its pullback of $\theta$ integrates to $g$, since
the symplectic pairs in the polarization pull back to dual pairs on
the curve. On $J$ the map is a translation. The two restrictions now
follow from \eqref{eq:statech}.
\end{proof}

\section{Locality of the physical transport}\label{sec:flow}

Work on the fixed Fock space of all square-integrable sections, using
physical distance and $\dd\mu$. A local measurement is a bounded
operator on the fermionic Fock factor of a region, with the usual
fermionic embedding. We use the charge preserving part, since gauge
averaging preserves the compression to fixed particle number. Disjoint
such algebras commute. Support is specified before projection.

Extend $H$ to $H_B$ by projecting each argument of each pair
separately with $B$. Use the bounded operator
\begin{equation}\label{eq:ambient}
 \mathcal H=H_B+\dd\Gamma(\Pi_D)-\dd\Gamma(B).
\end{equation}
At fixed $L$ these terms use finitely many one-particle modes.
In the $N$-particle sector the ground energy is $-N$ with the
prescribed ground projection $P$. Indeed the terms preserve the
number outside $U$, and with at least one electron outside, the
energy is at least $-N+1$. Theorems~\ref{thm:gap} and~\ref{thm:pins}
supply a gap $\delta>0$ in this sector. All generators below preserve
charge. We need no gap between sectors.

A flux velocity $a$ changes the unitary connection by $-2\pi i a$,
where $a$ ranges over a bounded smooth family of closed real one-forms
in reference units. Integral periods give a loop with endpoint
identification by the inverse of the circle-valued gauge, lifted to
Fock space. A unit pin velocity refers to the physical metric.

Partition $X$ into cells about a maximal unit-separated net $\Lambda$.
There are at most $C(1+r)^2$ centers in any ball of radius $r$.
Call an operator local at $x$ of strength $b$ if it is a norm-convergent
sum over integers $r\ge1$ of neutral operators on the cells meeting
the $r$-ball about $x$, of norms at most $C_m b(1+r)^{-m}$ for
every $m$, uniformly in the parameters. Equivalently one can use
approximants on these balls with rapidly decreasing error and total
norm $O(b)$, by differencing. A commutator of two such operators
is local at either center with the product strength times arbitrary
inverse powers of one plus the distance between centers. Indeed terms
with disjoint support vanish, and the larger radius in every remaining
pair controls both this distance and the radius of the union.

\begin{lemma}\label{lem:flow}
There are bounded self-adjoint generators $K_u$, linear in the
velocity $u$, with
\begin{equation}\label{eq:flow}
 \partial_u P=i[K_u,P],\qquad PK_uP=0,\qquad F(u,v)=P[K_u,K_v]P,
\end{equation}
where $F$ is the curvature of the projected connection. For motion
of one pin, $K_u$ is local of strength one at that pin, including at
collisions. For a flux direction $a$,
\[
 K_a=\sum_{x\in\Lambda}K_{a,x},\qquad K_{a,x}\ \text{local at }x
 \text{ of strength }L^{-1}.
\]
If $a(x)=0$ the strength there is $L^{-2}$. If $a$ vanishes on a fixed
reference neighborhood of $x$, the strength there is $\rapid$.
The decomposition is gauge covariant. On changing the background by
a smooth closed form vanishing on a fixed reference neighborhood
of $x$, $K_{a,x}$ changes in norm by $\rapid$.
\end{lemma}

\begin{proof}
First consider a smooth kernel with the bounds of
Lemma~\ref{lem:bergman}. Its block between cells $x,y$ has trace
norm rapidly decreasing in $d(x,y)$. Extend with smooth cutoffs in
larger unit charts and expand in two Fourier bases. Integration by
parts bounds the sum of absolute coefficients, and restriction to
cells is contractive. Each normalized rank-one kernel lifts to a
creation times an annihilation of norm at most one. Thus $\dd\Gamma(B)$
is a sum of local terms of strength one, grouped by the first cell
and symmetrized. Bounded multipliers on either side of a block are
allowed. The same localization for $H_B$ follows by integrating
\eqref{eq:energy} cell by cell and truncating the two row vectors in
\eqref{eq:exactjets} to balls. The frame connection term cancels in
the exterior product.

For the flux estimates let $D_0=\bar\partial_{\mathcal L}$ and
$R=(D_0D_0^*)^{-1}$ on $(0,1)$-forms. Differentiating $D_0B=0$ and
$B^2=B$ gives
\begin{equation}\label{eq:fluxB}
 \partial_a B=S_a+S_a^*,\qquad S_a=2\pi i D_0^*R\,a^{0,1} B .
\end{equation}
The lower bound on $D_0D_0^*$ from Lemma~\ref{lem:bergman} gives
exponential off-diagonal $L^2$ bounds on $R,D_0^*R$. Indeed test
$D_0D_0^*v=w$ against $e^{2h}v$, with $h$ a small positive multiple
of distance to the support of $w$. Taking real parts yields
\[
 \|D_0^*(e^hv)\|^2
 \le \|e^hw\|\|e^hv\|+C\|\dd h\|_\infty^2\|e^hv\|^2
\]
by the product rule, first with smooth Lipschitz approximants.
Absorb the last term and apply the product rule again. Interior
elliptic estimates on nested unit balls control derivatives by the
local $L^2$ norm and derivatives of the source, uniformly in physical
gauges.

Apply these estimates to columns of $a^{0,1}B$, including derivatives
in the other variable, summing source cells. The resulting kernel
and jet bounds have the extra factor $L^{-1}$, since the physical
derivatives of order $j$ of $a$ are $O(L^{-1-j})$. When $a(x)=0$
use instead $C L^{-2}(1+d(x,y))$ at source cell $y$. Polynomial
losses are absorbed by the rapid tails. When $a$ vanishes on a
reference ball about $x$, only macroscopically distant sources occur.
These estimates give the asserted strengths for the derivatives of
the block and pair terms. In a smaller ball the kernels and their
first flux derivatives change by $\rapid$ under a remote change of
background. For $B$ integrate \eqref{eq:fluxB} along that change.
For $S_a$ differentiate the right side, using
$\partial R=-R\,\partial(D_0D_0^*)R$. Each term contains either
the preceding derivative of $B$ or a differential operator supported
in the remote region. Apply the same weighted and interior estimates.

For the pins, cluster points at distance at most one by transitive
closure, counting multiplicities. Freeze this partition when computing
a derivative. Each cluster lies in a bounded chart. In a local
holomorphic frame use the divided differences at the first $j$ points
of that cluster, for each $j$ up to its size, of the holomorphic
evaluation row on projected sections. Their adjoints form columns
of a map $W_D$. Cauchy's formula on a slightly larger circle, with
denominator $\prod_{\ell\le j}(z-z_\ell)$, proves smoothness through
collisions, uniform bounds and rapid spatial tails, also for first
pin derivatives. For a flux change transport the holomorphic frame
by local gauge with primitive zero at the chart center. Its derivative
is $O(L^{-1})$ there on a bounded chart, or $O(L^{-2})$ if the
form vanishes at the center. Thus the column estimates hold for flux
derivatives with the distance weights above.

The Gram matrix $W_D^*W_D$ is uniformly positive. Otherwise take a
subsequence on which all intercluster distances have limits in
$[1,\infty]$. In each group at bounded distances, the limiting plane
functionals are independent by polynomial Hermite interpolation.
The local Fock normalization ensures invertible limiting frame changes,
after taking a subsequence. Different groups are orthogonal in the
limit. The inverse Gram matrix has rapid off-diagonal bounds between
clusters by the characteristic polynomial and the uniform lower bound.
Consequently
\[
 \Pi_D=W_D(W_D^*W_D)^{-1}W_D^*,\qquad
 \partial\Pi_D=(1-\Pi_D)(\partial W_D)(W_D^*W_D)^{-1}W_D^*
                      +\text{adjoint}
\]
give the required estimates. The flux derivative can be grouped by
the differentiated cluster, assigned to a nearest cell. Changes of
basis within a cluster do not affect that group's contribution since
$1-\Pi_D$ kills the columns. This gives gauge covariance. The same
off-diagonal bounds in the inverse matrix identity show that remote
changes have rapidly small effect on each local term. These arguments
prove the estimates before filtering.

We give the propagation argument to specify the uniformity for
continuum measurements. Following the spectral flow method
\cite{BMNSflow}, take $w$ real even Schwartz with integral one and
Fourier support in $(-\delta,\delta)$. Put
$W(t)=\int_t^\infty w(s)\dd s$ for $t>0$ and extend oddly.
Then $W$ has all absolute moments finite and
$\int W(t)e^{it\omega}\dd t=i/\omega$ for $|\omega|\ge\delta$.
Set
\[
 K_u=\int W(t)e^{it\mathcal H}(\partial_u\mathcal H)
                        e^{-it\mathcal H}\dd t.
\]
Matrix elements between the ground space and its complement in the
fixed sector give the first identity of \eqref{eq:flow}, and oddness
gives the second. Thus evolution by $iK_u$ on ground vectors is
physical parallel transport. The last identity follows by expanding
$P[\partial_uP,\partial_vP]P$.

This filter takes local inputs of strength $b$ to local outputs of
strength $b$. Indeed, decompose $\mathcal H$ into the self-adjoint
supported terms $h_Z$ above, indexed with multiplicity. For every $p$,
\[
 \sup_y\sum_{Z\ni y}|Z|(1+\operatorname{diam}Z)^p\|h_Z\|\le C_p
\]
by quadratic volume growth, where $|Z|$ counts cells. For large $r$
truncate the input to radius $r/8$, and evolve inside radius $r$
using only terms of diameter at most $s=r^{1/4}$. For this truncated
evolution $\tau_t$ and neutral $A,C$ on $Z_0,Y$ respectively,
\[
 \|[\tau_t(A),C]\|\le 2\|A\|\|C\|\,|Z_0|
          \exp(v|t|-\dist(Z_0,Y)/s).
\]
Here $v$ is independent of the truncation. Differentiate the commutator,
remove the commutator with the sum of evolved terms touching $Z_0$
by unitary conjugation, and bound the remaining integral by
$2\|A\|\sum_{Z\cap Z_0\ne\varnothing}\int_0^{|t|}
\|[\tau_{\pm u}(h_Z),C]\|\dd u$. Iteration gives chains of overlapping
supports ending at $Y$. For $j$ steps insert the factor
$\exp(j-\dist(Z_0,Y)/s)\ge1$ on contributing chains, using the cell
centers for distances. The interaction sum and the time simplex
volume give the bound.

In Duhamel's formula for the difference of evolutions, terms of
diameter greater than $s$ touching the ball have summed norm
$O_p(r^2 s^{-p})$. The remaining omitted terms touching it lie
at the boundary within distance $s$ and have total norm $O(r^2)$.
Apply the commutator estimate to these for $|t|\le r^{1/4}$.
All errors are rapidly small in $r$ times $b$, including the
remaining times after integration against $W$. Taking $r$ a small
fixed multiple of $L$ gives the remote comparison as well. Indeed,
on the truncated ball the two Hamiltonians and inputs differ by
$\rapid$ in norm, using truncations by cutting the kernel rows
to balls and differencing successive cuts.
\end{proof}

We also use the filter
$\mathcal E(A)=\int w(t)e^{it\mathcal H}Ae^{-it\mathcal H}\dd t$.
It has the same locality property. For neutral $A$ it commutes with
$P$ and $P\mathcal E(A)P=PAP$.

\section{Flux transport and protection on disks}\label{sec:protection}

Fix $D$ and use period-one coordinates on $J$, with closed
representatives for an integral symplectic basis. They may be changed
by exact forms, with the gauges normalized at the fixed basepoint.
This preserves the bundle and its Chern classes, since on the cover
the gauge for the change of representative intertwines the lattice
identifications. It need not preserve the projected connection.
Write $r=3^g$, and set $\mathcal F=iF/(2\pi)$.

\begin{proposition}\label{prop:protection}
For a closed disk contained in a slightly larger embedded disk in
the reference surface, and every bounded measurement $A_0$ supported
in the smaller disk,
\begin{equation}\label{eq:disk}
 \left\|P A_0 P-\frac{\tr(P A_0 P)}r P\right\|
           \le C_m L^{-m}\|A_0\|\qquad(m\ge1).
\end{equation}
The constants are uniform in fluxes and all ordered pin configurations.
One may take finitely many such disk pairs, or a compact smooth family
with uniform margins.
\end{proposition}

We give the proof in steps. The argument for $g\ge2$ uses both the
first and second Chern characters. On the torus one can instead start
with magnetic translations. The sphere has $r=1$.

\subsection{Local formulas for the curvature}

For any smooth real reference function $f$ put
$R_f=P\dd\Gamma(f)P=P\dd\Gamma(B f B)P$, where a one-particle
function denotes multiplication and all compressions act on $\ran P$.
For any neutral observable $A_x$ local at $x$ of strength $b$,
\begin{equation}\label{eq:densitycomm}
 \|[R_f,P A_x P]\|\le C b/L.
\end{equation}
Indeed the constant $f(x)$ contributes only a scalar. Apply the even
filter at the end of Section~\ref{sec:flow} to
$\dd\Gamma(B(f-f(x))B)$. Its compression is unchanged and it now
commutes with $P$. Before filtering it is the integral of the lifted
evaluation projectors weighted by $f(y)-f(x)$, by the resolution of
identity. Thus each filtered cell term at $y$ has strength at most
$C(1+d(x,y))/L$. Commute with $A_x$ and sum the rapid tails.

For fixed $a,b$ in the flux directions write
\begin{equation}\label{eq:fluxparts}
 \mathcal F(a,b)=\sum_{x\in\Lambda}P C_x(a,b)P,\quad
 C_x(a,b)=\frac{i}{4\pi}\sum_{y\in\Lambda}
 \big([K_{a,x},K_{b,y}]-[K_{b,x},K_{a,y}]\big).
\end{equation}
By Lemma~\ref{lem:flow} each $C_x$ is alternating, local at $x$
of strength $O(L^{-2})$, improved to $O(L^{-3})$ if either form
vanishes at $x$. For the terms in which that form occurs at $y$,
subtract a smooth closed form of size $O(d(x,y)/L)$ with its value
at $y$, using differentials of cutoff coordinates. The distance loss
is absorbed by the commutator tails. In particular $\mathcal F$ is
bounded. Furthermore,
\begin{equation}\label{eq:localwedge}
 \sum_j a_j\wedge b_j=0\quad\Longrightarrow\quad
 \sum_j\mathcal F(a_j,b_j)=O(L^{-1})
\end{equation}
for any fixed finite list. To see this, at each $x$ replace both
forms by linear combinations of two cutoff coordinate differentials
with the same values at $x$. This costs $O(L^{-3})$ per cell.
The replacements cancel by alternation in a two-dimensional space.

We will use the following variation bounds for \eqref{eq:fluxparts}
between two fluxes joined by a straight segment of bounded length.
The trace changes by $\rapid$, and the endomorphism changes by
$O(L^{-1})$ in parallel frames. To verify them, work termwise and
change the segment velocity $h$ to $h+\dd f$ vanishing on a fixed
reference ball about $x$. The local primitive extended by cutoff
has uniformly bounded smooth norms. The new segment has generator
commuting with $C_x$ up to $\rapid$ by Lemma~\ref{lem:flow} and
summation over the centers. Along it $C_x$ itself changes by $\rapid$,
by the remote comparison there, retaining only $y$ in a smaller ball.
Consequently the compressed term in the new parallel frame changes
by $\rapid$ throughout the segment. In the gauge identification
by the lift of $e^{2\pi i t f}$ at time $t$, the compressed terms for
the two paths agree by covariance. The two parallel frames differ
by a unitary whose infinitesimal change is given in one frame by
$\pm 2\pi i R_f$, from differentiating this gauge. Hence the cost of
comparing the two conjugations is $O(L^{-3})$ by
\eqref{eq:densitycomm}, and the trace has no such cost. Explicitly,
one may replace the term in the new parallel frame by its initial
value, differentiate only the relative unitary conjugating that
fixed value, and replace it back inside the commutator, since
$\|R_f\|\le N\|f\|_\infty$. Summing proves both bounds.

\subsection{The initial flux estimate in higher genus}

On extending parameter space to include exact directions, gauge
covariance gives $P(t)=e^{2\pi i t\dd\Gamma(f)}P e^{-2\pi i t\dd\Gamma(f)}$
along $\dd f$. Since multiplication operators commute,
\[
 F(\dd f,\dd h)=-(2\pi)^2[R_f,R_h].
\]
Indeed the projected connection in the two-parameter gauge frame is
constant with coefficients $2\pi i R_f,2\pi i R_h$.
By \eqref{eq:fluxparts} and \eqref{eq:densitycomm} the bounded
Hermitian matrix $Z=i[R_f,R_h]$ commutes with each of $R_f,R_h$
up to $O(L^{-1})$. This forces $Z=o(1)$ in fixed rank. Otherwise
pass to a subsequence with convergent ordered eigenvalues and use
the spectral block for a nonzero limiting eigenvalue. The off-block
entries of both $R_f,R_h$ tend to zero because of the separation
of the eigenvalues. The trace of $Z$ on the block then tends to
zero by taking the trace of the within-block commutator, a contradiction.
This argument allows the two original matrices to grow in norm.

Fix basis forms $a_1,b_1,\ldots,a_g,b_g$ with
$\int_X a_i\wedge b_j=\delta_{ij}$, and put $M=\mathcal F(a_1,b_1)$.
Every two-form of integral zero is exact and hence a finite sum
of $\dd f\wedge\dd h$, by writing a primitive as a sum of coordinate
one-forms times functions using a partition of unity. Thus
\eqref{eq:localwedge} gives, on the flux torus,
\begin{equation}\label{eq:approxM}
 \mathcal F=M\theta+o(1).
\end{equation}
The errors are uniform by the same subsequence argument. In a
compact family of metrics one can take the same basis forms on the
fixed reference surface. Write $\langle\cdot\rangle_J$ for normalized
Lebesgue integration. Using \eqref{eq:statech} at fixed $D$ and
Chern--Weil theory, integrate $\tr\mathcal F/r$ over the first
coordinate pair and $\tr(\mathcal F\wedge\mathcal F)/(2r)$ over the
first two pairs, averaging the unused coordinates. For $g\ge2$,
\[
 \langle\tr M/r\rangle_J=-1/3,\qquad
 \langle\tr M^2/r\rangle_J=1/9+o(1).
\]
Thus the mean squared Hilbert--Schmidt norm of $M+I/3$ tends to
zero. The parallel-frame variation estimate makes this uniform.
In particular $\mathcal F=-I\theta/3+o(1)$.

\subsection{A uniform commutator bound}

Let $U_a$ denote ground transport from a fixed basepoint around a
unit flux loop in direction $a$, including the endpoint identification.
For the tuple of basis loops write
\[
 \lambda(U)=\min_{\tr Z=0,\ \|Z\|_{\rm HS}=1}
                 \max_a\|[Z,U_a]\|_{\rm HS}.
\]
If $\mathcal F=-I\theta/3+o(1)$, then for basis directions $a,b$,
\begin{equation}\label{eq:weylloop}
 U_a U_b=e^{2\pi i\theta(a,b)/3}U_b U_a+o(1).
\end{equation}
Indeed the transport around the coordinate square in order
$a,b,-a,-b$ is $U_b^{-1}U_a^{-1}U_b U_a$. Removing a scalar
connection with the prescribed scalar curvature on the square
leaves curvature of norm $o(1)$. Its boundary transport differs
from the identity by at most the integral of the curvature norm:
use a frame parallel on one edge and on lines perpendicular to
that edge, then integrate the remaining connection coefficient.
The same argument preserves any uniform error order.

Every exact tuple in \eqref{eq:weylloop} in dimension $3^g$ is
irreducible. Take a common eigenvector for the $g$ commuting first
members of the pairs. Applying the second members with exponents
$0,1,2$ yields $3^g$ distinct joint eigenlines permuted transitively
up to phases. The commutant is scalar. Compactness therefore gives
a constant $c_*>0$ depending only on $g$ such that
$\lambda(U)\ge 3c_*$ for exact tuples, and $\lambda(U)\ge 2c_*$
for sufficiently accurate approximate tuples.

\paragraph{The torus starting point.}
On a flat torus take constant forms and let $\nabla^0$ be the
initial one-particle connection including any initial flux.
For a basis form $a$ choose the constant vector $v_a$ by
$\iota_{v_a}\dd A=2\pi a$. Its physical length is $O(L^{-1})$.
The unitary $M_a(s)=\exp(s\nabla^0_{v_a})$ is translation with
parallel transport. Conjugating the connection by it gives
$\nabla^0-2\pi i s a$ by the curvature commutator. It transports
the whole model to flux $sa$ relative to the initial value with
pins translated by $-s v_a$, jets included. Its exterior power
is parallel on this path: the compression of $\nabla^0_{v_a}$
to $U$ is zero since the $(0,1)$ derivative annihilates $U$
and its adjoint gives the other constant direction. This remains
true at flux $sa$ since $a(v_a)=0$.

For the gauge $G_a$ with $G_a^{-1}\dd G_a=2\pi i a$ the endpoint
operator on one-particle sections is $T_a=G_a^{-1}M_a(1)$.
The translation commutator and
$M_a(1)G_b=e^{2\pi i b(v_a)}G_b M_a(1)$ give
\[
 T_a T_b=e^{i\,\dd A(v_a,v_b)}T_b T_a
         =e^{2\pi i\theta(a,b)/Q}T_b T_a .
\]
The exponent is multiplied by $N$ on the exterior power.
Replacing the moving pins by fixed ones changes the transported
vectors in ambient norm by $O(L^{-1})$. Indeed interpolate the pin
displacement by a factor in $[0,1]$. The final vertical edge has
generator of norm $O(L^{-1})$, and the curvature on the strip is
$O(L^{-2})$ by \eqref{eq:flow}, since a pin generator commutes
with the flux sum up to $O(L^{-1})$ per unit pin speed. Apply the
same parallel-frame estimate on the strip. Products of two loop
operators thus agree on ground vectors with the corresponding
ambient products up to $O(L^{-1})$ by unitarity. More explicitly,
writing $\mathcal T_a=\bigwedge^N T_a$, we compare
$U_a U_b$ first with $\mathcal T_a U_b$ on the initial fiber,
then with $\mathcal T_a\mathcal T_b$ in the ambient space.
Only $U_b$ in the first comparison needs to preserve the initial
fiber. The translated pins of $\mathcal T_b$ cause no domain issue
in the second comparison. Since $N/Q\to1/3$,
this proves \eqref{eq:weylloop} for the starting torus with all pins.

\paragraph{Consequences of a positive bound.}
Suppose at a base flux $\lambda(U)\ge c_*$ for one smooth choice of
basis representatives. For a neutral observable $A_x$ local at $x$
of strength one, its compression has covariant derivative
$P i[A_x,K_a]P$ along each straight segment, holding $A_x$ fixed
in the ambient space. This has norm $O(L^{-1})$. At the endpoint
the large gauge also changes its compression by $O(L^{-1})$.
Here is the estimate even for arbitrary bounded local measurements.
For a term of radius $s$ inside a coordinate ball, subtract a constant
phase and take a real logarithm $f$ of the gauge there with
$\|f\|_\infty\le C(1+s)/L$, setting it to zero outside the support
cells. The subtracted constant does not act on neutral observables.
In differentiating the conjugation by $e^{it\dd\Gamma(f)}$ between
ground vectors, $\dd\Gamma(f)P=\dd\Gamma(fB)P$ has norm at most
$\|fB\|_1\le C(1+s)^3/L$ by the cell trace norm estimate.
Here $\|\cdot\|_1$ is trace norm. Sum with the rapidly decaying
term norms, treating radii above a fixed small multiple of $L$
by the trivial bound. Therefore $P A_x P$ commutes with every
basis holonomy up to $O(L^{-1})$. By the definition of $\lambda$,
\begin{equation}\label{eq:weakscalar}
 P A_x P=\frac{\tr(P A_x P)}r P+O_{c_*}(L^{-1}).
\end{equation}
The constants depend only on the locality bounds, not on the choice
of the operator. Transport along bounded straight segments gives the
same estimate at every other flux, since the observable there may
likewise be held fixed during comparison.

Now apply \eqref{eq:weakscalar} to the terms $L^2 C_x$ in
\eqref{eq:fluxparts}, for \emph{any} smooth choice of basis
representatives. Summing shows that the traceless flux curvature is
$O_{c_*}(L^{-1})$. Its normalized trace is $-\theta/3+\rapid$,
by the trace variation bound and the periods in \eqref{eq:statech}.
Thus \eqref{eq:weylloop} holds to $O_{c_*}(L^{-1})$, improving
$\lambda(U)$ to at least $2c_*$ at large $L$.

For $g=1$, by uniformization, choose the flat reference metric conformal to
the given metric and deform it smoothly to the given metric at fixed area
within that conformal class (so the complex structure does not move), using
the same closed basis forms. Choose
connections continuously along this path by taking primitives of
the differences of the area forms multiplied by $-iQ$. The ground
projections and transport are continuous for fixed $L$ by the gap
and smooth dependence of the one-particle projectors (identify
the spaces by the volume densities). All constants above are
uniform on this compact path. Hence $\lambda(U)$ cannot first reach
$c_*$, by the improvement just proved. The argument is uniform in
the base flux and the pins. For compact families one may instead use
normalized convex interpolation with a fixed flat metric on the
same torus. There the complex structure may move, and local
isothermal coordinates depend smoothly on the metric, as in
Section~\ref{sec:model}. For $g\ge2$ the initial bound already follows from
\eqref{eq:approxM} and the variance argument.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:protection}]
Choose all basis representatives zero on a neighborhood of the
measurement disk by subtracting differentials of cutoff primitives
on the larger disk. The preceding paragraph gives a uniform positive
commutator bound for these loops. Their generators commute with any
neutral norm-one measurement in the smaller disk up to $\rapid$:
use the vanishing estimate of Lemma~\ref{lem:flow} on a slightly
enlarged disk, and truncate all other terms to radii smaller than
the distance to the measurement region. The endpoint gauges are
constant there. Thus the compressed measurement commutes with
every loop up to $\rapid$, proving \eqref{eq:disk}.
\end{proof}

\begin{proposition}\label{prop:response}
On the full flux and ordered pin space, including the diagonals, the
traceless part of $F$ is $\rapid$. On flux directions
$\mathcal F=-I\theta/3+\rapid$, and \eqref{eq:weylloop} holds with
error $\rapid$. For pin directions at positive reference distance
from one another, the entire mixed curvature is $\rapid$. The same
rapid bound holds for the covariant derivative of $P n_c P$ under
motion of a pin a positive reference distance from $c$, where $n_c$
is the occupation of the normalized evaluation vector at $c$.
\end{proposition}

\begin{proof}
Use \eqref{eq:flow} for each pair of velocities. The commutators
are sums of local terms with at most polynomial strengths and
polynomially many centers, even in reference units for pin motion.
Truncate each term to fit a disk from a finite cover with a uniform
margin and apply \eqref{eq:disk}. The flux trace estimate and the
square argument give the flux conclusions. In particular $U_a^3$
commutes with every basis loop to rapid accuracy. Applying the
commutator bound to its traceless part shows that the cube is scalar
to that accuracy. The finite Heisenberg relations are projective:
the individual scalar phases depend on the choice of lifts.
For separated pin
velocities the commutators themselves are rapidly small. Finally
$n_c$ is local at $c$ by Lemma~\ref{lem:bergman} and independent of
the pins, so its compressed derivative is $P i[n_c,K_u]P$.
\end{proof}

\section{Exchange from the physical Berry curvature}\label{sec:braiding}

Fix the magnetic line and the flat flux. All lengths below, unless
indicated otherwise, are measured in the reference metric.
A separated family has a fixed positive lower bound on the distances
specified in the argument. We allow constants in $\rapid$ to depend on
these bounds and on the fixed paths. In this section we take $k\ge2$. Set
\[
 \Omega_{N,k}=\frac{i}{2\pi r}\tr F_{N,k},\qquad r=3^g,
\]
on the ordered pin space $X^k$. This is a real closed two-form, smooth
also at coincident pins. For the convention $\nabla=P\dd$, scalar
curvature on an oriented spanning disk gives the boundary transport
$\exp(2\pi i\int\Omega_{N,k})$. We will evaluate real curvature
integrals before exponentiating. This distinction matters both for
division by three and for the sign of an exchange.

\subsection{Single-pin calibration}\label{subsec:calibration}

For a fixed divisor $Z$ of $k-1$ spectators write
$\omega_Z(x)$ for the restriction of $\Omega_{N,k}$ to $x\mapsto x+Z$,
using the ordered pullback. On a coordinate disk a calibration can
be measured by putting all spectators outside a slightly larger disk.
Here and below spectator points can be repeated. The following
consequence of locality makes the choice immaterial.

\begin{lemma}\label{lem:singlepin}
There is a smooth two-form $\beta_{N,k}$ on $X$ such that
$\omega_Z(x)=\beta_{N,k}(x)+\rapid$ whenever $x$ is separated
from $Z$, uniformly also through collisions within $Z$.
In particular on separated configurations
\begin{equation}\label{eq:separatedpins}
 \Omega_{N,k}=\sum_{j=1}^k\operatorname{pr}_j^*\beta_{N,k}+\rapid .
\end{equation}
\end{lemma}

\begin{proof}
Take two choices of spectators remote from a small disk about $x$.
They can be connected by motions staying outside a slightly smaller
disk, since the complement is connected. The paths can have uniformly
bounded length by moving the points separately and allowing collisions.
For any small coordinate square $S$ of side $s$ in this smaller disk,
Stokes' theorem on the product of $S$ and the motion gives
\[
 \left|\int_S(\omega_Z-\omega_{Z'})\right|\le C_a s L^{-a}
 \qquad\text{for every }a.
\]
Indeed on the lateral faces only mixed components occur, rapidly small
by Proposition~\ref{prop:response}. We need no differentiability
estimate on the error along the interpolating motion.

At either endpoint the first derivatives in $x$ of the form coefficients
are bounded by a polynomial in $L$. To see this, keep the spectator
jet span fixed. The extra rank-one projector is formed from the component
of the normalized evaluation vector at $x$ orthogonal to this span.
Its norm before renormalization is $1+\rapid$ by
Lemma~\ref{lem:bergman}, using the cluster divided differences in
Lemma~\ref{lem:flow}. Their rapid tails and uniformly bounded inverse
Gram matrices apply even as distinct spectators approach one another.
The first two derivatives of the extra projector
are polynomially bounded in reference coordinates. The same follows
for $P$ by the contour formula and Theorem~\ref{thm:pins}, since
second quantization on this sector costs at most $N$. Now use
$F=P(\dd P\wedge\dd P)P$ on the fiber. Dividing by $s^2$, the
pointwise error is bounded by $C_a L^{-a}/s+C L^b s$ for some fixed
$b$. Take $s$ an arbitrarily small inverse power of $L$ and then $a$
sufficiently large. This proves the pointwise assertion between any
two such choices. Patch remote reference choices with a fixed smooth
partition of unity to obtain $\beta_{N,k}$. The mixed bound gives
\eqref{eq:separatedpins}.
\end{proof}

On a disk $\mathcal D$ containing the paths take a real primitive $\alpha$ of
$\beta_{N,k}$. For a braid in $\mathcal D$ define the single-particle factor by
\begin{equation}\label{eq:calibrationfactor}
 \exp\!\left(2\pi i\sum_j\int_{x_j}\alpha\right).
\end{equation}
The sum of the strands is closed as a one-chain, even for a permutation
of endpoints. Hence this factor is independent of the primitive.
One may use $\omega_Z$ in place of $\beta_{N,k}$, for any common
remote reference on a slightly enlarged disk, with a rapid error by
Stokes' theorem. In particular this prescription uses a single moving
pin in the same particle sector and at the same field. It removes the
one-body geometric phase as well as the magnetic area term.

\subsection{One collision}

For $k\ge2$, fix a small oriented closed disk $\mathcal D$, a spectator $y$
in its interior and $k-2$ other spectators $Z$ outside $\mathcal D$. Take
all these points separated from one another and from $\partial \mathcal D$.
Define
\begin{equation}\label{eq:collisionmass}
 m_{N,k}=\int_{\mathcal D}(\omega_{y+Z}-\beta_{N,k}).
\end{equation}
The value is independent of the indicated choices up to $\rapid$.
For fixed center $y$, shrinking to a smaller disk about $y$ costs a
rapid error by Lemma~\ref{lem:singlepin}. With that disk fixed one
may move the exterior spectators by Stokes' theorem on the swept
three-chain, since the moving directions pair only with a remote
boundary direction on its sides. Repeated exterior spectators are
allowed by the same argument. To move $y$ slightly, take a disk
containing its entire short motion in the interior and use the same
side estimate. Finitely many such moves and resizings suffice by
connectedness. Permutation symmetry gives the same number for each
pair. These arguments are uniform for choices in fixed separated
compact families, by a finite cover with smaller disks and bounded
length motions.

With $k-1$ distinct spectators fixed, integrate over $X$ in the moving
variable, isolating each spectator in its own disk.
Equations~\eqref{eq:pindegree} and \eqref{eq:collisionmass} give
\begin{equation}\label{eq:massbalance}
 -N-\frac{g}{3}
    =\int_X\beta_{N,k}+(k-1)m_{N,k}+\rapid .
\end{equation}
For $g=0$ the mixed cohomology of two copies of the surface vanishes.
Thus the integral of the single-pin background must be controlled
as well. We give one comparison that works for every genus.

\subsection{Removing one electron}\label{subsec:electron}

Use a prime to denote the sector $(N-1,k+3)$ at exactly the same
magnetic line. The identity
$3(N-1+g-1)+k+3=Q$ ensures that both sectors are completely filled
after imposing the pins. In this subsection we compare them only
on disks of small fixed size.

\begin{lemma}\label{lem:contraction}
Let $x$ range in a sufficiently small closed coordinate disk $\mathcal D$,
with $k-1$ fixed spectators $Z$ of which at most one is inside $\mathcal D$.
Assume the others are separated from $\mathcal D$. There is a point $c$
separated from $\mathcal D$ and all spectators such that, on $\mathcal D$,
\begin{equation}\label{eq:remotecontraction}
 \omega'_{Z+3c}-\omega_Z=\dd\lambda,\qquad
 \|\lambda\|_{C^0}=\rapid .
\end{equation}
The point may depend on the sector and flux, with uniform separation.
\end{lemma}

\begin{proof}
Write $e_c$ for a unit vector in the evaluation line at $c$ and
$a_c$ for its fermionic annihilator, $n_c=a_c^*a_c$.
At one $x_0$ in the disk let $P_0$ be the ground projection.
The reproducing identity for the one-particle Bergman kernel gives
\[
 \int_X B(c,c)\,\frac{\Tr(P_0 n_c)}{r}\,\dd\mu(c)=N,\qquad
 \int_X B(c,c)\,\dd\mu(c)=\dim U=Q+1-g ,
\]
where $U=H^0(X,\mathcal L_\xi)$ and $B(c,c)$ denotes
the diagonal in the Hermitian metric. The integrand's occupation
factor lies in $[0,1]$. As $N/(Q+1-g)\to1/3$ and the Bergman
diagonal is uniformly bounded, we can exclude small fixed
neighborhoods of the disk and the spectators of total Bergman weight
less than $(Q+1-g)/8$ and still find $c$ with occupation at least
$1/8$. By Proposition~\ref{prop:protection} the compression
$P_0n_cP_0$ is scalar up to a rapid error. Here one can truncate $e_c$
to a fixed small reference disk about $c$ with rapid error by
Lemma~\ref{lem:bergman} and the norm bound for fermionic annihilators.
In parallel frames the variation of $P n_cP$ is rapidly small on
$\mathcal D$ by Proposition~\ref{prop:response}, even as $x$ passes through
the interior spectator. Consequently
\[
 M=(P n_c P)|_{\ran P}\ \ge\ \tfrac1{16}\mathbf 1,\qquad
 \dd\log\det M=\tr(M^{-1}\nabla M)=\rapid .
\]

Evaluation of one electron at $c$ leaves a zero of order at least
three at $c$ for every remaining electron, by the pair divisibility.
Thus the fixed operator $a_c$ maps the bundle with pins $x+Z$ into
the primed bundle with pins $x+Z+3c$. The lower bound makes it
injective, and both ranks are $r$. This is a holomorphic isomorphism
on the disk because the two holomorphic subbundles lie in fixed
ambient spaces and $a_c$ is independent of $x$. The determinant
metric changes by the positive factor $\det M$. Hence
\[
 \omega'_{Z+3c}-\omega_Z
  =\frac{i}{2\pi r}\bar\partial\partial\log\det M
  =\dd\!\left(\frac{i}{4\pi r}(\partial-\bar\partial)\log\det M\right).
\]
This proves \eqref{eq:remotecontraction} with control only of the
first derivative of the logarithm.
\end{proof}

With all spectators outside a patch, Lemmas~\ref{lem:singlepin}
and \ref{lem:contraction} show that $\beta'-\beta$ is the differential
of a rapidly small one-form on that patch up to a rapidly small
two-form. Integrating against a fixed subordinate partition of unity
and integrating by parts gives
\[
 \int_X(\beta'-\beta)=\rapid .
\]
The same holds on any fixed small disk, including the boundary term.
Apply Lemma~\ref{lem:contraction} again with one spectator inside
such a disk. The exterior triple can be moved to three separate
external positions by the side estimate following
\eqref{eq:collisionmass}. Subtracting the background integrals proves
$m'=m+\rapid$. Subtract the two instances of \eqref{eq:massbalance}.
The left side increases by one and the spectator count by three.
We obtain
\begin{equation}\label{eq:thirdmass}
       m_{N,k}=\tfrac13+\rapid,\qquad
       \int_X\beta_{N,k}=-N-\tfrac{g+k-1}{3}+\rapid .
\end{equation}
In particular the local mass has been determined as a real number.
For two holes on a round sphere, compare Peng's analysis of
semicircular exchange after magnetic area subtraction
\cite[Theorem 1.1]{PengSphere}. The calibration
\eqref{eq:calibrationfactor} also subtracts the smooth curvature
contribution at macroscopic separations.

\subsection{The half turn}\label{subsec:exchange}

\begin{theorem}\label{thm:braiding}
Consider a fixed piecewise smooth braid in a coordinate disk, with
any remaining pins fixed outside the disk. Assume positive reference
separation throughout the braid. Let $b$ be its signed exponent,
normalized to $+1$ for a counterclockwise half turn of a pair.
After dividing by \eqref{eq:calibrationfactor}, the physical Berry
transport is
\begin{equation}\label{eq:braidtransport}
       \exp(i\pi b/3)\,\mathbf 1+\rapid
\end{equation}
in operator norm. In particular, for a simple counterclockwise
circuit of one pin, moving a second pin from outside to inside the
circuit multiplies the transport by $\exp(2\pi i/3)$ to rapid
accuracy. This comparison is of scalar multiples of the respective
identity operators and requires no identification of fibers.
\end{theorem}

\begin{proof}
Write $\beta=\beta_{N,k}$. On the ordered disk product use the
connection obtained by adding the scalar one-form
$2\pi i\sum_j\operatorname{pr}_j^*\alpha$ to $\nabla$, summing over
the moving coordinates. This divides the transport by
\eqref{eq:calibrationfactor}. The resulting normalized trace curvature is
\[
 \Upsilon=\Omega_{N,k}-\sum_j\operatorname{pr}_j^*\beta,
\]
restricted to these coordinates. Its traceless curvature is rapidly
small everywhere by Proposition~\ref{prop:response}, including through
collisions. Its full curvature is rapidly small on separated families,
by \eqref{eq:separatedpins}.

On any fixed parameter disk for this connection the boundary transport
is $\exp(2\pi i\int\Upsilon)\mathbf 1+\rapid$. Indeed choose a unitary
frame and split its connection matrix into the scalar trace divided by
$r$ and a traceless part. The scalar factor follows by Stokes' theorem.
The remaining unitary connection has curvature equal to the traceless
curvature. In radial gauge its one-form is the radial integral of that
curvature, hence rapidly small on the boundary. This argument applies
also to a half-disk or a square. In particular a fixed homotopy through
separated braids with fixed endpoints changes the calibrated transport
by a rapid error. The permutation identifications are canonical, since
the points determine the same divisor, and the added one-form is
symmetric.

Use an oriented coordinate centered at a pair, with all other pins
outside a small neighborhood. Parametrize a full disk of relative
displacements by $|w|\le a$ and set
\[
       x_1=(1-t/2)w,\qquad x_2=-tw/2,\qquad 0\le t\le1 .
\]
At $t=0$ the integral of $\Upsilon$ over this disk is
$m_{N,k}+\rapid$ by \eqref{eq:collisionmass}. It has the same value
at $t=1$ by closedness and Stokes' theorem, since the outer cylinder
$|w|=a$ stays separated. At $t=1$ the map $w\mapsto-w$ interchanges
the pair. The two half-disk integrals are therefore equal as real
numbers. Traverse the upper semicircle from $a$ to $-a$, followed
by the diameter back to $a$. The two halves of the diameter trace
the very same path of divisors in opposite directions. They give
inverse transports, including the added scalar term, because the
connection extends smoothly in the ordered variables through $w=0$
and the common physical fiber is unchanged by the swap. Thus the
semicircle alone, with the endpoint identification, has transport
\[
   \exp\!\left(2\pi i\,\tfrac12 m_{N,k}\right)\mathbf 1+\rapid
          = e^{i\pi/3}\mathbf 1+\rapid .
\]
This fixes the square root by a filling through coincidence.

For completeness, put the initial points on a line by a fixed
collision-free path and project a generic representative of the braid
onto this line. Between crossings, configurations with a given strict
order of projected coordinates in a round disk form a convex set.
Each simple crossing gives an adjacent positive or negative half
turn, conjugated by paths to a small disk around the pair. This is
the usual generation of the disk braid group. Only finitely many
fixed paths and homotopies are required, and compactness gives
positive separation on each. Conjugation preserves the scalar to the
same accuracy and the errors add in norm. This proves
\eqref{eq:braidtransport}. The exponent also equals the winding
of $\prod_{i<j}(x_i-x_j)^2$ among the mobile points in oriented
disk coordinates. A circuit about one further stationary point in
the disk adds two, while the calibration of the moving strand is
unchanged, proving the last assertion.
\end{proof}

\section{The charge of one pin}\label{sec:charge}

The electron contraction also measures the charge directly. We use a
reference state at the same magnetic field and particle number to
cancel the smooth background, which can depend on geometry.

\begin{corollary}\label{cor:charge}
Let $k\ge1$ be fixed. In a fixed reference disk $\mathcal D$ put one
pin $x$ and put the remaining $k-1$ pins $Z$ outside. Move $x$ to
an exterior point $x'$. Assume positive reference separation between
distinct pins and from the boundary at both endpoints. For arbitrary
normalized ground states in the indicated fibers,
\[
 \big\langle\mathcal N_{\mathcal D}\big\rangle_{x'+Z}
  -\big\langle\mathcal N_{\mathcal D}\big\rangle_{x+Z}
       =\tfrac13+\rapid,\qquad
 \mathcal N_{\mathcal D}=\dd\Gamma(B\mathbf1_{\mathcal D}B).
\]
Thus the pin carries excess charge $+e/3$ to the stated accuracy for
electron charge $-e$.
\end{corollary}

\begin{proof}
As in Lemma~\ref{lem:contraction}, let $n_y$ denote occupation of the
normalized evaluation vector at $y$. Write $P_D$ for the ground
projection with divisor $D$ and put
\[
 \rho_D(y)= B(y,y)\,\tr(P_D n_y P_D)/r .
\]
Integration against $\dd\mu$ on $X$ gives $N$. Integration on
$\mathcal D$ gives the normalized ground trace of
$\mathcal N_{\mathcal D}$ by the evaluation resolution. This operator
is bounded even on the ambient Fock space since $B\mathbf1_{\mathcal D}B$
is a positive contraction of rank at most $\dim U$. On the lowest level
it gives the compression of ordinary spatial particle number.
The normalized trace can be replaced by the expectation in any
normalized ground vector with rapid error, pointwise and after
integration. Indeed the occupation is local up to rapid tails, so
Proposition~\ref{prop:protection} applies after truncation, and the
area costs only $O(L^2)$.

We first record neutral clustering for two such occupations at fixed
positive reference distance. Put $P=P_D$ and use $\mathcal H$ from
\eqref{eq:ambient}. Take a smooth cutoff $\chi$ equal to zero below
$\delta/2$ and one above $\delta$, for the fixed-sector gap $\delta$.
Choose $f$ with
$\int f(t)e^{it\omega}\dd t=\chi(\omega)/\omega$, extended by zero
at $\omega=0$. This multiplier belongs to $L^2$ and all its positive
order derivatives to $L^1$. Consequently $f$ is locally integrable by
Plancherel and has rapid tails by integration by parts. The operator
\[
 C_y=\int f(t)e^{it\mathcal H}[\mathcal H,n_y]
                         e^{-it\mathcal H}\dd t
\]
is local of bounded strength at $y$ by the interaction sum and
propagation estimates of Lemma~\ref{lem:flow}. The commutator input
has this property by summing the rapidly decaying commutators over
centers. The input preserves charge. The spectral theorem in the
$N$-particle sector gives $C_y P=(1-P)n_yP$ and $PC_y=0$.
Thus for $c$ remote from $y$,
\begin{equation}\label{eq:neutralcluster}
       P n_c(1-P)n_yP=P[n_c,C_y]P=\rapid .
\end{equation}

At fixed $D$, take $c$ outside any prescribed sufficiently small disk
and remote from $D$ with $M=P n_c P|_{\ran P}\ge \mathbf1/16$,
as in the averaging argument of Lemma~\ref{lem:contraction}.
This only uses one configuration and works for $k=1$.
In the primed sector $(N-1,k+3)$ the map $a_c M^{-1/2}$ is unitary
from the old fiber onto the new fiber with pins $D+3c$.
The fermionic relations give
$a_c^*n_ya_c=n_c n_y+\rapid$ for $y$ remote from $c$,
since the two evaluation vectors have rapidly small overlap.
Using \eqref{eq:neutralcluster} and cyclicity of trace gives
\begin{equation}\label{eq:chargedensity}
    \rho'_{D+3c}(y)=\rho_D(y)+\rapid
\end{equation}
uniformly there. In particular this holds throughout the small disk.

For each $y$, define a background $\rho^0(y)$ using configurations
with all pins remote from $y$. Any two such choices agree up to
$\rapid$ by the remote derivative bound of
Proposition~\ref{prop:response}, moving the pins separately outside
a smaller disk about $y$. Use finitely many local reference choices
and a partition of unity. The same argument compares configurations
with one fixed pin near $y$ and all other pins remote, even allowing
a remote triple. Applying \eqref{eq:chargedensity} with all pins
remote and choosing $c$ also away from $y$ gives
$\rho^{0\prime}=\rho^0+\rapid$ on $X$.

For an isolated pin at $x$, let $d(x)$ be the integral of
$\rho^0-\rho_{x+Z}$ over a sufficiently small disk around $x$
containing no other pins. It is independent to rapid accuracy of
the disk and of the remote spectators by the same argument. Comparing
two configurations with just this pin moved between two separated
locations, take the remaining pins away from both. Integrate over
$X$, isolating each of the pin positions by disjoint disks.
The total is unchanged and the contributions near the common pins
agree up to rapid errors. Hence $d(x)$ is independent of $x$ to rapid
accuracy, say $d$. Close locations can be compared through a third
remote one. All comparisons can use a fixed finite choice of small
disks and uniformly bounded paths away from the test points.
We obtain
\[
 \int_X \rho^0\,\dd\mu=N+k d+\rapid .
\]
The identical construction gives $d'$ in the primed sector.
Apply \eqref{eq:chargedensity} on a small disk containing one pin
and choose $c$ remote. The exterior triple can be separated there
without changing the density on the test disk to the stated accuracy,
so $d'=d+\rapid$. Subtracting the displayed identity from its primed
version now gives $0=-1+3d+\rapid$. Finally the disk in the statement
can be larger than the test disk, since the two densities agree to
rapid accuracy on the rest of it.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}